\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Obstructions to exact Gibbs preservation by compact fermionic jumps},pdfauthor={Mark Gladden},pdfsubject={C162 / CXS61-12e research manuscript}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\CAR}{CAR}
\DeclareMathOperator{\cov}{cov}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\newcommand{\D}{\mathcal D}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\av}[1]{\int_{-\pi}^{\pi}#1\,\frac{\dd k}{2\pi}}
\newcommand{\yellow}[1]{\textbf{Open verification boundary.} #1}
\title{Obstructions to exact Gibbs preservation\\by compact fermionic jumps}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{8 November 2026}
\begin{document}
\twocolumn[{\maketitle
\begin{abstract}
We study whether a fermionic Gibbs state can be exactly stationary under Markovian dynamics whose individual jumps have strictly finite spatial support. For a periodic spinless $t$--$V$ chain on the full Fock space, we prove an obstruction for arbitrary nonlinear jumps at every fixed range $R$. Given any $\beta_{\min}>0$, a sufficiently small $R$-dependent neighborhood of zero interaction and centered chemical potential, and sufficiently large rings, every Gibbs-preserving GKLS representation with individual range-$R$ jumps has only scalar jumps, uniformly over all finite $\beta\ge\beta_{\min}$. The coherent Hamiltonian is arbitrary in this exact-stationarity statement. The proof combines a nonlinear occupation identity, a positive moment determinant, conserved XXZ charges in a specified normalization, and stability of full local states. Separately, a two-site certificate gives a drift bound $10^{-5}\norm{L^\circ}_{\op}^2$ for $\beta\in[1/8,1/6]$, $N\ge24$, and $|u|+|\mu|\le10^{-7}$. A free-chain theorem gives the simpler threshold $N\ge4R-2$ at any finite positive temperature and chemical potential. An explicit particle--hole argument also controls full local states at low temperature, with sufficient fixed-window rate $O_m((|u|+|\mu|)^{1/4}+\beta^{-1/2}+N^{-1/2})$ and a separate effective two-site domain. Exact symbolic checks and scoped Lean proofs support finite CAR algebra and arithmetic; they do not formalize the full physical theorem. These results concern exact compact support and do not exclude quasi-local or approximate Gibbs samplers.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize The analytic dependencies and the limited formal scope are specified in Section~\ref{sec:verification}.\end{center}
\vspace{0.6em}}]

\section{Introduction}
Local reservoirs offer a way to prepare thermal states without resolving the entire many-body spectrum. Their design depends on which requirement is imposed: exact stationarity of the full Gibbs density, accurate local observables, convergence in a weak system--bath coupling limit, or preparation with small spatial tails. We study exact stationarity when each jump has \emph{strictly compact spatial support}, allowing arbitrary nonlinear dependence on the fermionic operators within that support.

Several close results shape this question. Carlen, Huse, and Lebowitz prove an exact Gibbs obstruction for an ergodic dissipator confined to a common bath contact and develop a structural analysis of nonergodic contacts~\cite[Theorem 1, Corollary 2, Appendix A]{CHL2024}. Tupkary et al. show how conservation laws constrain a bath contact and formulate a normalized thermalization optimization problem~\cite{TDKP2023}. Their thermalization definition takes the long-time limit before the weak system--bath coupling limit. We instead require exact stationarity of the full density at a fixed generator. Distributed jumps need not share a proper contact, and their dissipative drifts may cancel. The argument below excludes those cancellations by one common conserved observable.

Nonlinear local Fermi-sea obstructions are already established. Zhang and Barthel's Proposition~9.2 includes finite-support polynomial jumps for a nontrivial \emph{pure} Fermi sea~\cite{ZB2024v4}. Their result already allows nonlinear jumps; its common-eigenvector argument relies on the purity of the target. Their earlier rationality results for uniquely determined stationary covariances of translation-invariant finite-range quasifree systems provide another close predecessor~\cite[Section IV]{ZB2022}. Building on these locality questions, we derive a necessity identity for arbitrary complex local matrices at a faithful mixed Gaussian target and extend the obstruction to weak interactions using a conserved observable.

The analytic ingredients have established origins. Positive graded CAR forms and scalar-kernel mechanisms occur in Bahn--Ko--Park~\cite{BKP2003}; Stragier, Quaegebeur, and Verbeure construct detailed-balance CAR semigroups with dynamically dressed operators~\cite{SQV1984}. The XXZ conservation hierarchy and boost construction are standard~\cite{GM1995,NF2020v3,NH2021}. Charge-flux balance is a familiar stationary-state diagnostic~\cite{LLR2017}. Local-operation semidefinite witnesses and normalized residual methods have been developed in Refs.~\cite{ALH2019,TDKP2023,SAR2026v2}. We combine these ingredients to construct a conserved observable whose dissipative drift is strictly positive in every nonscalar local complex direction. The estimate survives weak interactions through continuity of the full local density matrix, rather than through covariance control alone.

These exact-support obstructions are compatible with efficient preparation using spatial tails. For each fixed temperature, Tong and Zhan prove rapid mixing for sufficiently weak interactions, with an interaction threshold depending on temperature and a mixing statement restricted to states satisfying fermionic superselection~\cite[Theorem 1]{TZ2025v2}. Their construction uses time-filtered jump operators~\cite[Eqs. (10)--(13)]{TZ2025v2}; its locality analysis gives exponentially accurate local approximations to the thermally dressed jumps~\cite[Lemma 10]{TZ2025v2}. It does not impose the strict compact-support condition used here. Tang, Barad, and Wen study a different, pure-state question with linear jumps and exponential locality~\cite{TBW2026}. Time-dependent protocols, retained bath memory, and products of separated Kraus factors also use resources not included here.

The proof has three stages. Section~\ref{sec:free} derives the nonlinear occupation identity and the finite-ring free obstruction. Sections~\ref{sec:witness} and~\ref{sec:stability} construct a common positive conserved drift and transfer it to weak interactions at fixed range. Section~\ref{sec:quant} gives a separate two-site estimate with explicit constants, and Section~\ref{sec:lowT} supplies an effective low-temperature full-state estimate and a second certified domain. Section~\ref{sec:verification} records the analytic and formal verification boundaries.

\section{Model and main results}\label{sec:model}
Let $c_x$, $x\in\Z/N\Z$, obey the canonical anticommutation relations (CAR), and put $n_x=c_x^\dagger c_x$, $z_x=n_x-\one/2$. Hopping has unit amplitude. Define
\begin{equation}\label{eq:H}
\begin{split}
H_N(u,\mu)&=\sum_x h_x(u)-\mu\sum_x n_x,\\
h_x(u)&=-(c_x^\dagger c_{x+1}+c_{x+1}^\dagger c_x)
                  +u z_xz_{x+1},\\
\rho_{N,\beta,u,\mu}&=e^{-\beta H_N(u,\mu)}/\Tr e^{-\beta H_N(u,\mu)}.
\end{split}
\end{equation}
The trace is on the full $2^N$-dimensional Fock space, without conditioning on number or parity. The chemical potential is centered: in the convention with $u\sum n_xn_{x+1}$ its coefficient is $u+\mu$. At $\mu=0$ exact finite-volume half filling follows from particle--hole symmetry on even rings, not generally on odd rings.

A range-$R$ jump belongs to the full CAR algebra of one cyclic interval of at most $R$ sites. Jumps may have arbitrary complex coefficients, nonlinear degree, parity parts, scalar parts, locations, and rates. Rates are absorbed into the jumps. A sum of separated local operators is not automatically one compact jump. We consider
\begin{equation}\label{eq:GKLS}
\begin{split}
\mathcal L(\sigma)&=-i[K,\sigma]+\sum_\alpha\D[L_\alpha](\sigma),\\
\D[L](\sigma)&=L\sigma L^\dagger-\tfrac12\{L^\dagger L,\sigma\},
\end{split}
\end{equation}
with Hermitian $K$, and a finite sum or a convergent representation of a bounded finite-dimensional generator. CAR locality is not spin locality for arbitrary odd operators under a Jordan--Wigner map. Parity-mixed jumps are admitted mathematically; this does not assert a microscopic implementation violating fermion superselection.

\begin{theorem}[Fixed-range interacting obstruction]\label{thm:main}
For every fixed integer $R\ge1$ and every $\beta_{\min}>0$, there are $\varepsilon_{R,\beta_{\min}}>0$ and $N_{R,\beta_{\min}}$ such that, for every
\begin{equation}\label{eq:domain}
\begin{gathered}
\beta_{\min}\le\beta<\infty,\qquad N\ge N_{R,\beta_{\min}},\\
|u|+|\mu|<\varepsilon_{R,\beta_{\min}},
\end{gathered}
\end{equation}
exact stationarity $\mathcal L(\rho_{N,\beta,u,\mu})=0$ and individual jump range at most $R$ imply that every $L_\alpha$ is scalar. The coherent $K$ may be nonlocal and depend on $N$. The remaining purely coherent generator satisfies $[K,\rho_{N,\beta,u,\mu}]=0$.
\end{theorem}
Range is fixed \emph{before} the limits. There is no common nonzero interaction neighborhood for growing $R$. The theorem does not include $\beta=0$, arbitrary selected interacting ground states, fixed-number or fixed-parity targets, generic nonintegrable interactions, open chains, or arbitrary interacting chemical potentials. The size floor may be chosen at least $\max(5R,4R+2)$, but the actual threshold in this theorem is existential.

The next result has a narrower temperature domain and explicit constants. For an operator on $r$ sites write
\begin{equation}\label{eq:center}
L^\circ=L-2^{-r}\Tr_X(L)\one.
\end{equation}
The same scalar is obtained by tracing its full-ring embedding. The inclusion of a local CAR matrix algebra is a unital $*$-monomorphism and preserves operator norm, including for odd operators and wrapping intervals. Its unnormalized Hilbert--Schmidt norm instead acquires the square-root multiplicity factor $2^{(N-r)/2}$.

\begin{theorem}[Explicit two-site certificate]\label{thm:R2}
For all $\beta\in[1/8,1/6]$, $N\ge24$, and $|u|+|\mu|\le10^{-7}$, there is a conserved Hermitian charge $Q_3(u)$ such that every complex jump on at most two consecutive CAR sites obeys
\begin{equation}\label{eq:R2gap}
\Tr\!\left(\rho_{N,\beta,u,\mu}\D[L]^*Q_3(u)\right)
       \ge10^{-5}\norm{L^\circ}_{\op}^{2}.
\end{equation}
Consequently exact stationarity under \eqref{eq:GKLS} forces all such jumps to be scalar, for arbitrary Hermitian $K$. Both ring parities and wrapping intervals are covered. The index $3$ denotes the free hopping distance, not the conventional XXZ charge number.
\end{theorem}
The constants in Theorem~\ref{thm:R2} are sufficient and deliberately conservative. They do not quantify the full domain of Theorem~\ref{thm:main}. Section~\ref{sec:lowT} supplies a separate effective low-temperature modulus and domain; a computable bridge across all intermediate temperatures remains open.

\section{The free mixed-state mechanism}\label{sec:free}
We first consider a faithful, gauge-invariant, translation-invariant Gaussian target with occupations $0<f_k<1$, where $c_k=N^{-1/2}\sum_xe^{-ikx}c_x$ and $k=2\pi j/N$. The dynamics need not preserve Gaussianity.

\subsection{An occupation identity for nonlinear jumps}
For a parity-homogeneous $L_p$, $p\in\{0,1\}$, set
\begin{equation}\label{eq:deriv}
\begin{aligned}
 d_xL_p&=c_xL_p-(-1)^pL_pc_x,\\
 \bar d_xL_p&=c_x^\dagger L_p-(-1)^pL_pc_x^\dagger.
\end{aligned}
\end{equation}
The same definitions apply to mode $k$. Then
\begin{equation}\label{eq:occupation}
\begin{split}
\Tr(n_k\D[L_p]\rho_f)
={}&(1-f_k)\langle(d_kL_p)^\dagger d_kL_p\rangle_f\\
 &-f_k\langle(\bar d_kL_p)^\dagger\bar d_kL_p\rangle_f.
\end{split}
\end{equation}
To prove it, order mode $k$ first, write $\rho_f=\diag((1-f)\tau,f\tau)$, and write $L$ in blocks $\left(\begin{smallmatrix}U&V\\W&T\end{smallmatrix}\right)$. Direct multiplication gives the occupation change
\[
(1-f)\Tr(\tau W^\dagger W)-f\Tr(\tau V^\dagger V).
\]
For the commutator derivatives, the additional squared block is $(T-U)^\dagger(T-U)$; for anticommutators it is $(T+U)^\dagger(T+U)$. Its two contributions have opposite coefficients $f(1-f)$ and cancel. The remaining diagonal blocks give exactly \eqref{eq:occupation}. This is a block-matrix identity for arbitrary complex $U,V,W,T$.

For a general jump, cross-parity terms vanish in the even target expectation of $n_k$. This is an expectation identity, not replacement of a parity-mixed dissipator by two separate dissipators. Since $[n_k,\rho_f]=0$, the coherent contribution vanishes for every $K$. Summing \eqref{eq:occupation}, stationarity requires
\begin{equation}\label{eq:balance}
(1-f_k)A(k)-f_kB(k)=0.
\end{equation}
Here $A$ and $B$ are sums of positive derivative Gram forms.

If $L_p$ lies in an $R$-site interval, all derivatives outside it vanish. Fourier transformation therefore makes $A,B$ nonnegative real trigonometric polynomials of degree at most $d=R-1$. Starting positions contribute only canceling phases. For a wrapping interval, unwrapped consecutive coordinates define a nonnegative circle polynomial agreeing at every physical grid point, since $e^{ikN}=1$. No translation invariance of the bath is used.

If both polynomials vanish, faithfulness makes all local graded derivatives zero. Equivalently, expanding $L$ in Majorana words, a derivative removes each present Majorana with nonzero coefficient. Thus only the scalar word survives. The complete norm calculation is given in Section~\ref{sec:kernel}.

\subsection{A finite-ring zero count}
\begin{theorem}[Free nearest-neighbor obstruction]\label{thm:free}
Let $u=0$, allow any finite $\mu$, and replace the hopping amplitude by any real $t\ne0$. At every finite $\beta>0$, $N\ge4R-2$ and exact Gibbs stationarity force every individual range-$R$ jump to be scalar, for arbitrary Hermitian $K$.
\end{theorem}
\begin{proof}
Equation~\eqref{eq:balance} gives $A(k)=e^{\beta\mu}e^{2\beta t\cos k}B(k)$ on the momentum grid. Add the equations at $k$ and $-k$. An even trigonometric polynomial of degree $d$ is a polynomial in $x=\cos k$ of degree at most $d$. Thus
\[
p(x_j)=e^{a x_j}q(x_j),\qquad a=2\beta t\ne0,
\]
at $\lfloor N/2\rfloor+1$ distinct cosine values, with $\deg p,\deg q\le d$.

If $p-e^{ax}q$ has $2d+2$ distinct zeros, so does $e^{-ax}p-q$. After $d+1$ derivatives, Rolle's theorem gives at least $d+1$ zeros of $e^{-ax}(D-a)^{d+1}p$. Its polynomial factor has degree at most $d$ and hence vanishes identically. The operator $D-a$ is invertible on that finite polynomial space, so $p=0$ and then $q=0$. The size condition supplies $2d+2$ nodes. Positivity implies that vanishing even sums force $A=B=0$, and the derivative kernel gives the claim.
\end{proof}

The necessity reduction also gives a same-range \emph{existence} replacement: factor the aggregate $R\times R$ Gram matrices and translate their linear creation and annihilation filters around the ring. Their gain/loss symbols are $A,B$, so \eqref{eq:balance} fixes the entire Gaussian product target. Appendix~\ref{app:replacement} gives the normalization and explains why this is full-density stationarity, not only covariance balance. Common zeros of $A,B$ can leave dark modes; the replacement need not reproduce the original dynamics, mixing time, or uniqueness. Gaussian projection~\cite{KO2013v2} and explicit Gaussian gain/loss constructions~\cite{FGA2022} are close methodological antecedents, but neither replaces the necessity proof for arbitrary nonlinear jumps.

\section{A conserved positive drift}\label{sec:witness}
For an observable $Q$, define
\[
\D[L]^*Q=L^\dagger QL-\tfrac12\{L^\dagger L,Q\}.
\]
The basic stationary-state test is elementary.
\begin{lemma}[Common conserved witness]\label{lem:stationarity}
Suppose $[Q,\rho]=0$ and every allowed jump satisfies $\Tr(\rho\D[L]^*Q)\ge\kappa\norm{L^\circ}_{\op}^2$, with $\kappa>0$. If \eqref{eq:GKLS} fixes $\rho$, every jump is scalar, independently of $K$.
\end{lemma}
\begin{proof}
Cyclicity gives $\Tr(Q[-iK,\rho])=-i\Tr([\rho,Q]K)=0$. Stationarity is therefore a sum of nonnegative jump drifts equal to zero. Each vanishes and hence $L^\circ=0$. The same conclusion holds for a convergent sum of these nonnegative drifts.
\end{proof}
For $L=A+c\one$, direct expansion gives
\begin{equation}\label{eq:gauge}
\begin{gathered}
\D[A+c\one](\sigma)=\D[A](\sigma)-i[H_c,\sigma],\\
H_c=\frac{i}{2}(\bar cA-cA^\dagger).
\end{gathered}
\end{equation}
Thus the target $Q$ drift is scalar-shift invariant. Both the trace cancellation and the matrix gauge identity are included in the scoped formalization; the physical positive lower bound is not.

\subsection{Conserved charges with fixed free normalization}\label{sec:charges}
We use the standard regular difference-$R$ transfer/boost theorem of Grabowski--Mathieu, Section~2, Eqs.~(2.8)--(2.20)~\cite{GM1995}. Explicit constructions and basis choices for XYZ/XXZ charges are further developed in Refs.~\cite{NF2020v3,NH2021}. The hierarchy is an external analytic input, not a new integrability theorem.

Here is the finite normalization needed for this application. In formal translation classes of even local CAR words, define a bulk map $\mathcal B$. For a density $q$ supported on $[0,\ell-1]$, expand $[h_b,q]$ for $-1\le b\le\ell-1$. If a term $vM$ has leftmost site $a$, contribute $(b-a)v\tau_{-a}M$ and combine identical anchored words. This is a finite polynomial operation; its support increases by at most one. It represents the formal boost within the commuting transfer family, not the literal position-weighted finite periodic Hamiltonian.

Starting with $q_1=-h$, define, for positive odd $r$,
\begin{equation}\label{eq:recursion}
q_{r+2}=\frac{\mathcal B^2q_r-2r^2q_r-r(r-1)q_{r-2}}{r(r+1)},
\end{equation}
omitting the last term at $r=1$. These densities are Hermitian, even, number conserving, polynomial in $u$, and supported on at most $r+1$ sites. Their periodic sums commute with $H_N(u,\mu)$ once the supports embed. Appendix~\ref{app:boost} states the exact six-vertex normalization and CAR descent.

At $u=0$, the one-particle boost acts on a symbol $a(k)$ as $\mathcal B_0a=-2i\cos k\,a'(k)$. For $\operatorname{Hop}_r(k)=2\cos(rk)$, direct differentiation gives
\begin{equation}\label{eq:boostfree}
\begin{split}
\mathcal B_0^2\operatorname{Hop}_r={}&r(r+1)\operatorname{Hop}_{r+2}
 +2r^2\operatorname{Hop}_r\\
 &+r(r-1)\operatorname{Hop}_{r-2}.
\end{split}
\end{equation}
Equations~\eqref{eq:recursion}--\eqref{eq:boostfree} prove inductively $q_r(0)=\operatorname{Hop}_r$ in translation classes. Only $q_1,q_3,\ldots,q_{2R-1}$ are needed at fixed $R$. Low-order exact checks are useful audits, not a proof of all orders.

\subsection{A strictly positive moment determinant}\label{sec:moment}
For the infinite centered free reference, put
\[
\begin{gathered}
f_\beta(k)=(1+e^{-2\beta\cos k})^{-1},\\
t_j=(-1)^j\av{\cos((2j+1)k)f_\beta(k)}.
\end{gathered}
\]
The partial-fraction expansion of $\tanh$ gives the positive moment representation
\begin{equation}\label{eq:measure}
\begin{gathered}
t_j=\int_0^1x^j\dd\nu_\beta(x),\qquad
\nu_\beta=\sum_{v\ge0}\frac{r_v}{\beta s_v}\delta_{r_v^2},\\
a_v=\frac{(2v+1)\pi}{2\beta},\quad s_v=\sqrt{1+a_v^2},\quad
r_v=(s_v+a_v)^{-1}.
\end{gathered}
\end{equation}
For completeness, $\tanh z=\sum_{v\ge0}8z/((2v+1)^2\pi^2+4z^2)$. Substitute $z=\beta\cos k$, integrate each Fourier coefficient, and use partial fractions in $e^{ik}$. The odd coefficient is $(-1)^jr_v^{2j+1}/(\beta s_v)$. Absolute convergence justifies the interchange. The measure is finite, with infinitely many distinct positive-mass atoms in $(0,1)$; also $0<t_j\le t_0\le1/\pi$.

Write $d=R-1$, $n=\lfloor d/2\rfloor$, $s=\lfloor R/2\rfloor$, $p=n+1$. Use harmonics $r_i=2(s+i)+1$, $0\le i\le n$, all greater than $d$ and at most $2R-1$. Define
\begin{equation}\label{eq:M}
M_{0i}=t_{s+i},\qquad M_{ai}=t_{s+i-a}+t_{s+i+a}\ (1\le a\le n).
\end{equation}
The first row is not doubled. If $e=n(n+1)/2$, then
\begin{equation}\label{eq:det}
\begin{aligned}
\Delta_R&:=(-1)^e\det M\\
&=\frac1{p!}\int_{(0,1)^p}\prod_jx_j^{s-n}\prod_{a<b}(x_b-x_a)^2\\[-2pt]
&\hspace{12mm}\times\prod_{a<b}(1-x_ax_b)\prod_j\dd\nu_\beta(x_j)>0.
\end{aligned}
\end{equation}
To prove the identity, use $\phi_0=1$, $\phi_a=x^a+x^{-a}$ and expand the two determinants in Andr\'eief's identity for $M_{ai}=\int\phi_a(x)x^ix^s\dd\nu$. Each entry is integrable because $s\ge n$. Each $\phi_a$ is monic of degree $a$ in $y=x+x^{-1}$. Its determinant is a Vandermonde in $y$, while $\det[x_j^i]$ is a Vandermonde in $x$. The relation
\[
y_b-y_a=-\frac{(x_b-x_a)(1-x_ax_b)}{x_ax_b}
\]
proves \eqref{eq:det}. Distinct positive-mass atoms give strict positivity, not merely nonnegativity.

Let $M^{(0,i)}$ delete row zero and column $i$. Set
\begin{equation}\label{eq:weights}
\begin{gathered}
c_i=-(-1)^{e+i}\det M^{(0,i)},\quad
w_i=(-1)^{s+i}c_i,\\
W_\beta(k)=2\sum_{i=0}^nw_i\cos(r_i k).
\end{gathered}
\end{equation}
Empty determinants are one. Cofactor expansion gives $Mc=(-\Delta_R,0,\ldots,0)^{\mathrm T}$. Cosine products, reflection, and $f_\beta(k+\pi)=1-f_\beta(k)$ then give
\begin{equation}\label{eq:cancellation}
\begin{gathered}
\av{W_\beta f_\beta}=-2\Delta_R,\\
\av{W_\beta f_\beta e^{ijk}}=0\quad(1\le|j|\le d).
\end{gathered}
\end{equation}
Indeed even cosine order $2a$ is row $a$ of \eqref{eq:M}, up to its sign. Sines vanish by reflection. For odd $j$, $W_\beta\cos(jk)$ is $\pi$-periodic, so its $f$-weighted mean is half its zero unweighted mean. Also $W_\beta$ has no Fourier component of degree at most $d$. The cofactor bounds give
\begin{equation}\label{eq:weightsbound}
|w_i|\le a_R:=n!(2/\pi)^n,\qquad \sum_i|w_i|\le C_R:=pa_R.
\end{equation}
No division by the potentially small determinant is used.

At $\beta\to\infty$, dominated convergence gives
\begin{equation}\label{eq:endpoint}
t_j\longrightarrow\frac1{\pi(2j+1)}
 =\int_0^1x^j\frac{\dd x}{2\pi\sqrt x}.
\end{equation}
Substituting this positive density into \eqref{eq:det} is independently strictly positive. Continuity on the compactified interval $[\beta_{\min},\infty]$ therefore proves
\begin{equation}\label{eq:deltastar}
\Delta_{R,*}:=\inf_{\beta\ge\beta_{\min}}\Delta_R(\beta)>0.
\end{equation}
Positivity at each finite temperature alone would not establish this infimum. No monotonicity in $\beta$ is assumed.

\subsection{The full complex scalar kernel}\label{sec:kernel}
Let $L=\sum_pL_p$ lie in an $R$-site algebra. The infinite-reference version of \eqref{eq:occupation} gives a local drift
\[
F_\beta(L)=\av{W_\beta[(1-f_\beta)A-f_\beta B]}.
\]
Here $V_p(k)=\sum_xe^{-ikx}d_xL_p$ and $A(k)=\sum_p\omega_\beta(V_p^\dagger V_p)$; $B$ uses $\bar d_x$ and $e^{ikx}$. The finite-mode $1/N$ cancels against the mode sum in the charge. These polynomials have degree at most $d$, and their constant-coefficient sum is
\[
S_\beta(L)=\sum_{p,x}\omega_\beta\!\left((d_xL_p)^\dagger d_xL_p+
 (\bar d_xL_p)^\dagger\bar d_xL_p\right).
\]
Equations~\eqref{eq:cancellation} give the exact identity
\begin{equation}\label{eq:positive}
F_\beta(L)=2\Delta_R(\beta)S_\beta(L).
\end{equation}

Let $B_J$ be phased unitary Majorana words, orthonormal under normalized trace, and write $L=\sum_J\ell_JB_J$. A graded Majorana derivative removes a present generator with magnitude two and otherwise vanishes. For a fixed removed generator, distinct words have trace-orthogonal images. Combining annihilation and creation derivatives yields
\begin{equation}\label{eq:kernel}
\begin{split}
&\sum_{p,x}\Tr_X\!\left((d_xL_p)^\dagger d_xL_p+
 (\bar d_xL_p)^\dagger\bar d_xL_p\right)\\
&\hspace{12mm}=2^{R+1}\sum_J|J|\,|\ell_J|^2
 \ge2\Tr_X((L^\circ)^\dagger L^\circ).
\end{split}
\end{equation}
This proves positivity on the entire complex quotient of dimension $4^R-1$, including odd, non-Hermitian, and parity-mixed directions. It is related to the graded positive forms of Bahn--Ko--Park~\cite{BKP2003}; their thermally dressed derivatives are not generally compact in a dispersive lattice. SQV's time-integrated CAR construction is likewise dynamically dressed~\cite{SQV1984}. The present estimate applies these ideas to the full complex local quotient and combines them with the conserved finite-range separator.

A local density lower bound must stay positive as $\beta\to\infty$. Let $T_R$ be the $R$-site compression of the occupied-half-circle projection, with diagonal $1/2$ and off-diagonal entries $\sin((x-y)\pi/2)/(\pi(x-y))$. Both $T_R$ and $I-T_R$ are positive definite: a nonzero finite Fourier polynomial cannot vanish on an open half-circle. Staggered conjugation interchanges them. Since $f_\beta$ and $1-f_\beta$ dominate half their respective half-circle indicators, set
\[
\delta_R=\tfrac12\lambda_{\min}(T_R)>0,\qquad \ell_R=\delta_R^R.
\]
Every local covariance occupation and vacancy eigenvalue is at least $\delta_R$, so the Gaussian $R$-site density has least eigenvalue at least $\ell_R$. Consequently
\begin{equation}\label{eq:freegap}
F_\beta(L)\ge4\Delta_{R,*}\ell_R\norm{L^\circ}_{\HS,X}^{2}
             \ge4\Delta_{R,*}\ell_R\norm{L^\circ}_{\op}^{2}.
\end{equation}
The Hilbert--Schmidt norm here uses the \emph{unnormalized local} trace. Global faithfulness estimates that vanish as $\beta\to\infty$ would not suffice.

\section{The fixed-window interacting limit}\label{sec:stability}
Use the conserved charge
\begin{equation}\label{eq:Q}
Q_{\beta,N}(u)=\sum_iw_i(\beta)\sum_x\tau_xq_{r_i}(u).
\end{equation}
Its densities have support at most $2R$. For a jump on $X=[0,R-1]$, only $3R-1$ translated density envelopes meet $X$; their union has $m=5R-2$ sites. Disjoint \emph{even} densities commute with any local CAR jump, so their adjoint dissipator is zero. This does not assert that an odd CAR-local jump is a local superoperator on all distant odd observables.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figures/support_window.pdf}
\caption{Locality geometry for a two-site jump. The dark segment is its support $X=\{0,1\}$. Each labeled row is a four-site envelope for one translated even charge density. The five overlapping envelopes have union $Y=\{-3,\ldots,4\}$. In general, $3R-1$ envelopes fit inside a $5R-2$-site comparison interval. These are support bounds, not a claim that every density uses every site.}\label{fig:window}
\end{figure}

Let $E_R(u)$ bound the coefficient $\ell^1$ change of the weighted density from $u=0$, uniformly in $\beta$ using \eqref{eq:weightsbound}. The finite polynomial construction gives $E_R(u)\to0$. Define the full local trace error
\[
r_R(N,u,\mu)=\sup_{\beta_{\min}\le\beta<\infty}
 \norm{\rho_{N,\beta,u,\mu}|_Y-\omega_\beta|_Y}_1.
\]
The elementary bound $\norm{\D[L]^*A}\le2\norm{A}\norm{L}_{\op}^2$ yields, after scalar centering,
\begin{equation}\label{eq:driftcompare}
\begin{aligned}
&|F_{N,\beta,u,\mu}(L)-F_\beta(L)|\\
&\quad\le2(3R-1)\bigl[E_R(u)+C_Rr_R(N,u,\mu)\bigr]
\norm{L^\circ}_{\op}^2.
\end{aligned}
\end{equation}
Split the difference into the charge change in the interacting state and the free charge in the state difference. This explains the coefficient $C_R$, rather than an extensive norm proportional to $N$.

\begin{lemma}[Joint local limit]\label{lem:local}
For each fixed finite interval $Y$ and $\beta_{\min}>0$,
\begin{equation}\label{eq:locallimit}
\lim_{\substack{N\to\infty\\ |u|+|\mu|\to0}}
 \sup_{\beta_{\min}\le\beta<\infty}
 \norm{\rho_{N,\beta,u,\mu}|_Y-\omega_\beta|_Y}_1=0.
\end{equation}
There is no condition on $N|u|$, $\beta|u|$, or $\beta|\mu|$.
\end{lemma}
\begin{proof}
Embed a centered ring interval in the infinite CAR chain and put its periodic seam far from $Y$. Extend its state to the infinite algebra by composing with the trace-preserving conditional expectation onto that finite CAR algebra; restrictions to the ring are unchanged. Compare periodic and open dynamics by Duhamel, evolving a local test with the \emph{open} dynamics. The even seam term has two remote endpoints, so the fermionic Lieb--Robinson bound sums decaying distances to those endpoints. It need not have bounded diameter in the line metric. Next compare open interacting and free dynamics: summing the even local perturbation commutators gives $C_A(T)(|u|+|\mu|)$ uniformly in volume on every bounded real-time interval. This uses the ordinary commutator bound for even interactions~\cite[Theorem 3.1(i)]{NSY2018v3}, and applies also to odd local tests.

Take any sequence $N_j\to\infty$, $(u_j,\mu_j)\to0$, and $\beta_j\ge\beta_{\min}$, and a weak-star state limit. If $\beta_j\to b<\infty$, Gaussian-smear a local $B$:
\[
B_{j,a}=\sqrt{a/\pi}\int_{\R}e^{-at^2}\alpha_j^t(B)\dd t.
\]
Its imaginary translate at $i\beta_j$ has kernel $e^{-a(t-i\beta_j)^2}$, dominated by a common integrable Gaussian because this subsequence of $\beta_j$ is bounded. Cut off the integral at a fixed real time, use the uniform local-dynamics convergence there, then let the cutoff grow. This passes both smeared operators and the finite-volume KMS identity to the limit. Gaussian smearing supplies a dense analytic core, so the limit is $b$-KMS. The free dynamics has a unique $b$-KMS state on the \emph{full} CAR algebra~\cite[Section 2.2]{AJPP2007}, namely $\omega_b$.

The branch $\beta_j\to\infty$ requires a different argument. Every finite Gibbs state satisfies
\begin{equation}\label{eq:energyineq}
\Tr(\rho_\beta A^\dagger[H,A])\ge-\frac{\norm{A}_{\op}^2}{e\beta}.
\end{equation}
In an energy eigenbasis, discard nonnegative terms. For a negative energy difference $-\Delta$, use $p_b=p_ae^{-\beta\Delta}$ and $\Delta e^{-\beta\Delta}\le1/(e\beta)$. Summing $p_a|A_{ab}|^2$ bounds the remainder by $\norm{A}^2/(e\beta)$. This estimate is dimension independent and needs no gap.

For fixed local $A$, commutators with the perturbation vanish as $u_j,\mu_j\to0$, and the even seam is eventually disjoint. The limit obeys $\omega(A^\dagger[H_0,A])\ge0$ and is free-dynamics invariant. If $C$ is its covariance and $h_0$ the one-particle multiplier $-2\cos k$, annihilation and creation tests give
\[
[C,h_0]=0,\qquad h_0C\le0,\qquad h_0(I-C)\ge0.
\]
The local linear tests extend to all one-particle vectors by norm density, since $h_0$ is bounded. Invariance makes $C$ commute with its spectral projections. On each spectral interval bounded away from zero, the two inequalities force $C=0$ on positive energies and $C=I$ on negative energies. There is no $\ell^2(\Z)$ zero-mode subspace of $h_0$, because its Fourier zeros have measure zero. Hence $C=\one_{(-\infty,0)}(h_0)$. Projection covariance fixes the full CAR state: in the GNS representation, positive-energy annihilators and negative-energy creators annihilate the cyclic vector; the CAR recursion fixes every monomial expectation to the Fermi-sea values. This proves uniqueness of the limit without assuming interacting ground-state uniqueness.

The reference $\omega_{\beta_j}$ has the same local limit in either branch. On a fixed finite algebra, weak-star convergence implies trace-norm convergence. Any failure of \eqref{eq:locallimit} would give a sequence with a positive lower error bound and one of these two contradictory subsequences.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose $N$ above the support/conservation floor. By \eqref{eq:locallimit} and $E_R(u)\to0$, choose $N_{R,\beta_{\min}}$ and $\varepsilon_{R,\beta_{\min}}$ so that the coefficient in \eqref{eq:driftcompare} is smaller than $2\Delta_{R,*}\ell_R$. Equation~\eqref{eq:freegap} then gives a positive target drift at least $2\Delta_{R,*}\ell_R\norm{L^\circ}_{\op}^2$. Exact conservation and number conservation imply $[Q_{\beta,N}(u),\rho]=0$. Translation invariance handles every ordinary or wrapping patch. Apply Lemma~\ref{lem:stationarity}.
\end{proof}
The interacting marginal need not be Gaussian; covariance convergence alone would not suffice.

\section{A quantitative two-site region}\label{sec:quant}
We now prove Theorem~\ref{thm:R2} without the all-order hierarchy. A single explicit four-site charge suffices. Put $T_x=c_x^\dagger c_{x+1}+c_{x+1}^\dagger c_x$, $C_x=[h_x,h_{x+1}]$, and
\begin{equation}\label{eq:q3}
\begin{split}
A_x&=-(1+u^2/4)T_x+2u z_xz_{x+1},\\
q_x&=[h_{x+2},C_x]+\tfrac12[h_{x+1},C_x]-\tfrac12A_x+h_x,\\
Q_3(u)&=\sum_xq_x.
\end{split}
\end{equation}
Direct CAR expansion gives Hermiticity, number conservation, $q_x(0)=c_x^\dagger c_{x+3}+c_{x+3}^\dagger c_x$, and
\begin{equation}\label{eq:q3bound}
[Q_3,H_N]=0\ (N\ge10),\qquad
\norm{q_x(u)-q_x(0)}\le3|u|+u^2/2.
\end{equation}
Appendix~\ref{app:q3} supplies all coefficients and the finite translation-class certificate. Its universal local cancellation, rather than a finite list of tested rings, proves conservation for every $N\ge10$.

\subsection{A full local-state modulus}
For an $m$-site interval $Y$, write $\varepsilon=|u|+|\mu|$. We claim that, for $0<\beta\le1/6$, $\varepsilon\le1/500$, and $N\ge\max(m+2,4)$,
\begin{equation}\label{eq:modulus}
\begin{split}
r_m&:=\norm{\rho_{N,\beta,u,\mu}|_Y-\omega_\beta|_Y}_1\\
&\le\frac{m+50}{6}\varepsilon+10m^2\delta_{N,m},\\
\delta_{N,m}&=\frac{2\,4^{-(N-m+1)}}{1-4^{-N}}.
\end{split}
\end{equation}
This is a many-body state estimate followed by a \emph{separate} Gaussian comparison.

For the first leg, discard an irrelevant scalar and interpolate bond terms with
\[
V_x=u z_xz_{x+1}-\tfrac\mu2(z_x+z_{x+1}),\quad v:=\norm{V_x}\le\varepsilon/2.
\]
All interactions are even, and their bond norms obey $J\le1001/1000$. Connected $k$-edge sets on a cycle containing an edge number $k$ for $k<N$ and one for $k=N$. Thus the animal-growth constant $\alpha=3/2$ is valid. Kliesch et al.'s Theorems~1 and 4~\cite{KLI2014} give the response identity and generalized-covariance bound
\begin{equation}\label{eq:clustering}
|\cov_\rho^\tau(A,B)|\le
 \frac{4a}{\ln3(1-q)}\norm{A}\norm{B}q^d,
\end{equation}
where $q=\alpha e^{2\beta J}(e^{2\beta J}-1)<1$, $a$ is the smaller support boundary, and $aq^d/(1-q)\le\ln3$. For our parameters,
\[
e^{1001/3000}<1397/1000,\quad
q<1663827/2000000<5/6.
\]
For an edge, $a\le2$; distance $d\ge16$ is safe since $12(5/6)^{16}<1<\ln3$. At shorter distance use the unconditional Schatten--H\"older bound $|\cov^\tau(A,V_x)|\le2v$ for $\norm A\le1$. There are at most $m+31$ near bonds and two bonds per positive-distance shell, giving
\[
\sum_x|\cov^\tau(A,V_x)|
\le v[2m+62+576(5/6)^{16}]<v(2m+100).
\]
Duhamel response integrated over interpolation and $\tau$ yields the first term of \eqref{eq:modulus}. Trace-norm duality can be restricted to even Hermitian contractions because both states are even and parity averaging is contractive. No interacting Gaussian assumption is made. This is a model-specific application of established locality and stability theory~\cite{KLI2014,CAP2023}.

For the free-to-free leg, $f_\beta$ is analytic and bounded by one in $|\operatorname{Im}k|\le\ln4$: the imaginary part of its exponent has magnitude at most $5/8<\pi/2$. Contour shifting gives $|g_d|\le4^{-|d|}$ for its Fourier coefficients. Exact discrete aliasing then gives, for $|d|\le m-1$,
\[
|g_d^N-g_d|\le\delta_{N,m}.
\]
This includes $d=0$ and odd rings. The denominator and the displacement $m-1$ cannot be dropped.

Both free compressed covariances $C,D$ have spectra in $[a,1-a]$, $a=2/5$, as does their linear interpolation. Write their Gaussian density as the normalized exponential of $-\dd\Gamma(K)$, where $K=\log(I-C)-\log C$. The matrix-log integral formula bounds the derivative along the interpolation by $2\norm{D-C}/a$. A normalized-exponential Duhamel derivative has trace norm at most twice its Hamiltonian derivative norm. Since $\norm{\dd\Gamma(K')}\le m\norm{K'}$, integration gives
\[
\norm{\Gamma(C)-\Gamma(D)}_1\le(4m/a)\norm{C-D}
\le10m^2\max_{jk}|C_{jk}-D_{jk}|.
\]
This proves \eqref{eq:modulus}. Sharper free-state bounds are available~\cite{BIT2024}; they likewise do not license covariance-only control of a general interacting mixed marginal.

\subsection{Exact rational subtraction}
At $R=2$ the separator is $W=2\cos3k$ and $\Delta_2=t_1$. Keeping the first atom in \eqref{eq:measure}, for $\beta\in[1/8,1/6]$,
\[
\sqrt{\beta^2+\pi^2/4}<8/5,\quad r_0>5\beta/16,\quad
(\beta s_0)^{-1}>5/8,
\]
so $t_1>625\beta^3/32768\ge625/2^{24}$. The two-site free density has eigenvalue floor $4/25$. Equations~\eqref{eq:positive}--\eqref{eq:kernel} imply
\[
F_\beta(L)\ge(25/2^{20})\norm{L^\circ}_{\op}^2.
\]
Five charge densities and eight sites enter the perturbation. Define the sufficient coefficient
\[
\kappa(\varepsilon,N)=\frac{25}{2^{20}}
 -10\left[\frac{38\varepsilon}{3}+\frac{\varepsilon^2}{2}+640\delta_{N,8}\right].
\]
For $0\le\varepsilon\le10^{-7}$ and $N\ge24$, monotonicity gives
\begin{equation}\label{eq:arithmetic}
\begin{aligned}
\kappa(\varepsilon,N)&\ge\kappa(10^{-7},24)\\
&=\frac{751570299116696914587991}
 {72057594037927680000000000000}\\
&>\frac1{100000},
\end{aligned}
\end{equation}
where $\delta_{24,8}=32768/281474976710655$. The term $38\varepsilon/3$ is $3\varepsilon$ from the charge change plus $29\varepsilon/3$ from the local state. The alias decreases with $N$. This proves \eqref{eq:R2gap}, and Lemma~\ref{lem:stationarity} proves Theorem~\ref{thm:R2}.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figures/certificate_budget.pdf}
\caption{Budget of the sufficient two-site drift bound at $\varepsilon=10^{-7}$ and $N=24$, in units of $10^{-5}$. The free lower bound is reduced by the charge/state perturbation term $10(38\varepsilon/3+\varepsilon^2/2)$ and the finite-ring alias term $6400\delta_{N,8}$. The remaining coefficient is $1.0430133\times10^{-5}$, above the claimed $10^{-5}$ threshold. Bars evaluate the exact rational formula; they are not measured drifts or estimates of the optimal parameter region.}\label{fig:budget}
\end{figure}

The same sufficient estimate is negative at $(N,\varepsilon)=(20,10^{-7})$ and $(24,10^{-6})$; at $(23,10^{-7})$ it is positive but below $10^{-5}$. These are failures to certify a chosen gap, not preserving-bath counterexamples. Neither $N=24$ nor $10^{-7}$ is asserted optimal.

\section{Effective low temperature local states}\label{sec:lowT}
The compactness argument above gives no rate on the unbounded-temperature branch. We now obtain one directly from free energy and a finite particle--hole algebra. This estimate controls the full interacting marginal; it does not replace it by a Gaussian state. Its constants depend strongly on the fixed window size. All distances below are unhalved trace norms of states restricted to the physical CAR subalgebra. Excitation control of local observables also appears in the continuum high-density dynamics of Fresta et al.~\cite[Theorem 3.7, Section 4.2]{FPS2024v1}; here a finite auxiliary CAR algebra controls the entire local state.

Write $P_N=\one_{(-\infty,0)}(h_{0,N})$, where the one-particle energies are $\epsilon_k=-2\cos k$. Choose the pure free reference $\Omega_N$ with the strictly negative modes occupied and the zero modes empty. For an $m$-site interval $X$, put
\begin{equation}\label{eq:lowfloor}
\begin{split}
a_{m,N}=\min\{&\lambda_{\min}((P_N)_X),\\
&\lambda_{\min}(I-(P_N)_X)\}.
\end{split}
\end{equation}
This is a covariance floor, not a lower bound on the many-body density eigenvalue.

\begin{proposition}[Energy to full local state]\label{prop:lowstate}
Let $N\ge3$ and let $\sigma$ be any translation-invariant state on the full periodic CAR ring, without assuming evenness or Gaussianity. For a cyclic $m$-site interval $X$, define the excess free-Hamiltonian energy density
\[
\delta=N^{-1}(\Tr\sigma H_{0,N}-E_0(H_{0,N})).
\]
If $a_{m,N}>0$ and $0\le\delta\le2$, then
\begin{equation}\label{eq:lowstate}
\norm{\sigma|_X-\Omega_N|_X}_1
\le 2\sqrt{\frac{m}{a_{m,N}}\left(\sqrt{2\delta}+\frac2N\right)}.
\end{equation}
For the Gibbs state of \eqref{eq:H},
\begin{equation}\label{eq:lowenergy}
\begin{split}
\delta&\le |u|/2+|\mu|+\frac{\log2}{\beta},\\
\delta&\le |u|+2|\mu|+\frac{2}{\beta^2}+\frac{4\log2}{\beta N}.
\end{split}
\end{equation}
No Gaussian, gap, or $\beta|u|$ assumption is imposed.
\end{proposition}
\begin{proof}
Put $Q_N=I-P_N$ and, using the real symmetric site-space projector, define the canonical particle--hole modes
\[
b_x=c(Q_Ne_x)+c^\dagger(P_Ne_x).
\]
The coefficient vectors in this display are real. With $c(v)=\sum_xv_xc_x$ and $c^\dagger(v)=c(v)^\dagger$, complex linear extension reads $b(v)=c(Q_Nv)+c^\dagger(P_N\overline v)$. The site modes obey the CAR, annihilate $\Omega_N$, and satisfy $c_x=b(Q_Ne_x)+b^\dagger(P_Ne_x)$. Let $V_X$ be the span of $P_Ne_x,Q_Ne_x$ for $x\in X$. Its dimension is at most $2m$, and $\CAR(X)$ is contained in $\CAR_b(V_X)$. The two orthogonal families have Gram matrices $(P_N)_X$ and $I-(P_N)_X$. Their frame operator therefore satisfies
\[
S_X:=\sum_{x\in X}\bigl(|P_Ne_x\rangle\langle P_Ne_x|
 +|Q_Ne_x\rangle\langle Q_Ne_x|\bigr)\ge a_{m,N}\Pi_{V_X}.
\]
Define the positive $b$-occupation matrix by $G_{xy}=\Tr(\sigma b_x^\dagger b_y)$. It commutes with cyclic translation, hence with $P_N,Q_N$, and has constant diagonal $e=\Tr G/N$. For $E_X=\sum_{x\in X}|e_x\rangle\langle e_x|$,
\[
\begin{split}
\Tr(GS_X)&=\Tr[(P_NGP_N+Q_NGQ_N)E_X]\\
&=\Tr(GE_X)=me.
\end{split}
\]
All frame vectors, and the projection onto $V_X$, are real in this convention. Indeed $\langle b(v)^\dagger b(v)\rangle=v^\dagger Gv$; for a real orthonormal basis of $V_X$, summing this identity gives $\langle N_{V_X}\rangle=\Tr(G\Pi_{V_X})\le me/a_{m,N}$. No reality assumption on $G$ is made. This identity is the point where translation invariance is used; no reflection or gauge invariance of $\sigma$ is needed. On the auxiliary Fock space,
\[
I-|\mathrm{vac}\rangle\langle\mathrm{vac}|\le N_{V_X}.
\]
The standard pure-state fidelity bound~\cite[Theorem 1, Eq. (46)]{FvdG1998} and contraction under restriction give $\norm{\sigma|_X-\Omega_N|_X}_1\le2\sqrt{me/a_{m,N}}$. The auxiliary vacuum is pure even though its restriction to the physical window generally is not. The restriction is to the embedded CAR matrix algebra, not an unsigned tensor-factor trace in a fixed site ordering. Positivity and norm contraction apply to arbitrary states on this algebra, including odd coherences. This argument uses no Wick identity for $\sigma$.

The total $b$ number is $\sum_k e_k=Ne$, where $e_k=1-\langle n_k\rangle$ below zero and $e_k=\langle n_k\rangle$ at and above zero. This is a summed identity: Fourier particle--hole conjugation reverses the hole momentum. The excitation energy is $N\delta=\sum_k|\epsilon_k|e_k$. For $0<\eta\le2$, the two arcs $|\epsilon_k|\le\eta$ contain at most $N\eta/2+2$ grid points. Indeed their total length is $4\arcsin(\eta/2)\le\pi\eta$. Hence
\[
e\le\delta/\eta+\eta/2+2/N.
\]
Taking $\eta=\sqrt{2\delta}$, or its limiting value when $\delta=0$, proves \eqref{eq:lowstate}. The $2/N$ term explicitly retains possible Fermi-level zero modes.

For \eqref{eq:lowenergy}, center the perturbation as $V'=u\sum_xz_xz_{x+1}-\mu\sum_xz_x$, with norm at most $N(|u|/4+|\mu|/2)$. Compare the Gibbs free energy to the pure trial state $\Omega_N$ and use $S(\rho)\le N\log2$. The difference of the two $V'$ expectations is at most $2\norm{V'}$. This yields the first bound in \eqref{eq:lowenergy} independently of volume.

For the second bound, introduce
\[
\begin{split}
Z_{\mathrm{ex}}(t)&=\Tr e^{-t(H_{0,N}-E_0)}\\
&=\prod_k(1+e^{-t|\epsilon_k|}).
\end{split}
\]
Gibbs variational duality for the free reference gives $S(\rho)\le tN\delta+\log Z_{\mathrm{ex}}(t)$. If $M(y)$ counts $|\epsilon_k|\le y$, the preceding grid estimate implies $M(y)\le Ny/2+2$ for all $y\ge0$. Summing the integral representation of $\log(1+e^{-t|\epsilon_k|})$ yields
\[
\log Z_{\mathrm{ex}}(t)=\int_0^\infty\frac{tM(y)}{e^{ty}+1}\,\dd y
 \le\frac{N}{2t}+2\log2.
\]
Here we used $(e^x+1)^{-1}\le e^{-x}$ only in the term proportional to $y$. Set $t=\beta/2$ in $N\delta\le2\norm{V'}+S(\rho)/\beta$ and rearrange. This proves the second bound, including the zero-mode contribution.
\end{proof}

Translation invariance and the zero-mode term are essential. At $N=8$, filling the two free zero modes leaves $\delta=0$ but changes the one-site density from $3/8$ to $5/8$; a bound omitting $2/N$ would falsely force equality of the local states. Translation invariance cannot be discarded either: a localized excitation need not satisfy the identity $\Tr(GS_X)=me$.

The same energy argument applies to a translation-invariant perturbation with known centered norm, including a nonintegrable one. Such a perturbation need not preserve the conserved charge required for a bath obstruction.

Let $a_{m,\infty}$ be the analogue of \eqref{eq:lowfloor} for the half-circle covariance. Bounded-variation quadrature gives
\[
|(P_N)_{ij}-(P_\infty)_{ij}|\le(2+\pi|i-j|)/N,
\]
so $a_{m,N}\ge a_{m,\infty}-m(2+\pi(m-1))/N$. A separate free-to-free Majorana expansion gives
\begin{equation}\label{eq:lowalias}
\begin{split}
&\norm{\Omega_N|_X-\Omega_\infty|_X}_1\\
&\quad\le\frac{2^{m+1}m(2m-1)!![2+\pi(m-1)]}{N}.
\end{split}
\end{equation}
To see this, each distinct-Majorana contraction changes by at most $2[2+\pi(m-1)]/N$. The Pfaffian expansion of a $2s$-point moment has $(2s-1)!!$ products of $s$ contractions, each of modulus at most one. Telescope each product and use Parseval in the unitary Majorana basis followed by the trace/Hilbert--Schmidt inequality. Only this free-to-free step uses Wick's rule.

Equations~\eqref{eq:lowstate}--\eqref{eq:lowalias} give an explicit fixed-window modulus of order $(|u|+|\mu|)^{1/4}+\beta^{-1/2}+N^{-1/2}$ near the zero-temperature free reference. Here $N$ is large enough that $a_{m,N}\ge a_{m,\infty}/2>0$; the mixed term obeys $(\beta N)^{-1/4}\le(\beta^{-1/2}+N^{-1/2})/2$. The exponent is a sufficient bound, not an optimal critical exponent.

\begin{corollary}[An effective low temperature two-site domain]\label{cor:lowT}
For all finite $\beta\ge10^{17}$, $N\ge10^{17}$ and $|u|+|\mu|\le10^{-32}$, the conserved two-site witness satisfies
\[
\Tr(\rho\D[L]^*Q_3(u))\ge\frac1{100}\norm{L^\circ}_{\op}^2.
\]
Thus an exactly Gibbs-preserving representation with individual jumps of range at most two has only scalar jumps, even with arbitrary coherent $K$.
\end{corollary}
\begin{proof}
The exact reference certificate in Appendix~\ref{app:lowT} gives $a_{8,\infty}>10^{-5}$, hence $a_{8,N}>1/200000$. Equations~\eqref{eq:lowstate} and \eqref{eq:lowenergy} give an eight-site error below $38\cdot10^{-6}$ to $\Omega_N$. Equation~\eqref{eq:lowalias} contributes $199264665600/N<2\cdot10^{-6}$, so the error to $\Omega_\infty$ is below $r=1/25000$.

At the infinite free endpoint, $t_1=1/(3\pi)>1/10$ and the two-site density floor is $(1/2-1/\pi)^2>1/36$. Hence the free drift is greater than $\norm{L^\circ}_{\op}^2/90$. With $d=3\varepsilon+\varepsilon^2/2$ and $\varepsilon=10^{-32}$, five local charge densities give an error at most $10[d+(1+d)r]\norm{L^\circ}_{\op}^2$. Exact rational subtraction gives $1/90-10[d+(1+d)/25000]>1/100$. Conservation, scalar centering and Lemma~\ref{lem:stationarity} finish the argument.
\end{proof}
These extreme constants demonstrate an effective nonempty domain; they are not physically useful tolerances. The result does not supply computable uniform constants throughout the intermediate interval $[1/6,10^{17}]$. The earlier qualitative all-temperature theorem and the separate high-temperature certificate remain distinct.

\section{Scope and verification}\label{sec:verification}
The results are exact-preservation theorems, without detailed balance, translation invariance of the bath, frustration freeness, uniqueness, or a relaxation-rate assumption. At infinite temperature, on-site equal gain and loss provide a positive control outside the hypotheses. At zero hopping, product-state gain and loss do likewise. Nonzero spatial tails, global momentum jumps, or multi-site products across the system escape individual compact support.

Arbitrary coherent control disappears only at the exact target, where $[Q,\rho]=0$. For a nearby stationary $\sigma$, scalar centering shifts $K$ through \eqref{eq:gauge}; $[Q,\sigma]$ need not vanish. Any residual-to-distance bound must retain $\norm{[K,Q]}$ or impose commutation on the centered coherent term. Sarma et al.'s normalized residual/distance framework~\cite[Lemma 1, Eq. (37)]{SAR2026v2} is a relevant predecessor. We claim no unrestricted-control approximation floor.

\subsection{What has and has not been formalized}
The accepted Lean checkpoint rebuilt all fourteen inherited scientific modules and their audit from source. Two new modules prove the actual block-CAR occupation identity for both graded signs and the full complex two-mode scalar kernel with the necessary odd-parity hypothesis. The occupation proof uses concrete annihilator and number matrices in an arbitrary finite block dimension; the two-mode proof retains the Jordan--Wigner sign. A third new module proves the positive rational quadratic form behind the eight-site reference floor. The fourth proves real square-root and rational composition statements, conditional on the physical low-temperature inequalities. Thus the actual CAR identities, the rational matrix certificate, and the conditional scalar composition have different scopes.

This is still not complete formal verification. The auxiliary-CAR frame/vacuum trace-distance argument, Gibbs variational estimate, Fourier quadrature, reference-covariance identification, charge conservation, moment integration and clustering remain analytic. The new arithmetic drift consequence explicitly assumes the physical free-gap and comparison inequalities. All-order normalization and support identities, and the restricted endpoint and alternant identities, retain their original formal scope. The current entropy-refined scalar source is paired with its later successful compile and signature audit, not with its earlier pre-refinement log; the supplementary accepted-log map records this distinction.
The stationary-reduction module has an unnormalized full-matrix Hilbert--Schmidt drift premise. Appendix~\ref{app:formal} derives the required dimension factor; the physical Gibbs drift has not been instantiated in that theorem.

\yellow{The actual finite CAR occupation and two-mode kernel identities are now formalized, but the physical conserved-drift inequality has not been joined to the stationary-reduction theorem. Equation~\eqref{eq:normbridge} repairs the normalization analytically. Neither $10^{-5}$ nor the low-temperature $1/100$ is the formal full-ring Hilbert--Schmidt constant.}

The computational evidence and historical source-access gaps are detailed in Appendix~\ref{app:access}. Exact algebra, finite diagnostics and analytical arguments are kept distinct; the inspected literature does not establish universal priority.

\clearpage\onecolumn\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\section{Same-range linear replacement}\label{app:replacement}
Here the target is the faithful Gaussian product state of Section~\ref{sec:free}, with arbitrary occupations $0<f_k<1$. After aligning and padding the jump intervals, factor their aggregate derivative Gram matrices. Choose vectors $g_a,\ell_b\in\C^R$ so that
\[
A(k)=\sum_a\left|\sum_{x=0}^{R-1}g_{a,x}e^{-ikx}\right|^2,\qquad
B(k)=\sum_b\left|\sum_{x=0}^{R-1}\ell_{b,x}e^{ikx}\right|^2.
\]
The factorization includes the $1/N$ already present in the mode derivative Gram matrices. Define all cyclic translates
\[
J^+_{a,y}=\sum_xg_{a,x}c_{x+y}^\dagger,\qquad
J^-_{b,y}=\sum_x\ell_{b,x}c_{x+y},\qquad y\in\Z/N\Z.
\]
Each has range at most $R$. Writing $g_a(k)=\sum_xg_{a,x}e^{-ikx}$ and $\ell_b(k)=\sum_x\ell_{b,x}e^{ikx}$ makes the normalization explicit:
\[
J^+_{a,y}=N^{-1/2}\sum_ke^{-iky}g_a(k)c_k^\dagger,\qquad
J^-_{b,y}=N^{-1/2}\sum_ke^{iky}\ell_b(k)c_k.
\]
The discrete Fourier identity $N^{-1}\sum_y e^{i(k-k')y}=\delta_{kk'}$ cancels all off-diagonal mode terms in their summed dissipator, giving exactly
\[
\sum_k\bigl(A(k)\D[c_k^\dagger]+B(k)\D[c_k]\bigr).
\]
At the diagonal product target, the one-mode gain/loss contribution vanishes when $(1-f_k)A(k)=f_kB(k)$. Fermionic ordering strings cancel on that even diagonal density. Thus the whole density, not merely its two-point function, is stationary, with zero coherent term. If both rates vanish at a mode, no condition or uniqueness is imposed there. A nonscalar original jump makes the aggregate Gram data nonzero by faithfulness and the graded scalar kernel. This is an existence statement, not an equivalence of generators.

\section{Transfer normalization and periodic CAR descent}\label{app:boost}
The bulk charge construction in Section~\ref{sec:charges} uses a specific normalization of the established six-vertex transfer family. In a local even Jordan--Wigner representation,
\[
h=-\tfrac12(X\otimes X+Y\otimes Y)+\tfrac u4Z\otimes Z.
\]
Put $D=-u/2$, $g=D^2-1$, and use entire formal series
\[
C(z)=\sum_{j\ge0}\frac{g^jz^{2j}}{(2j)!},\qquad
S(z)=\sum_{j\ge0}\frac{g^jz^{2j+1}}{(2j+1)!}.
\]
No square-root choice or division by $u$ is required. Define
\begin{equation}\label{eq:Rmatrix}
\mathcal R(z)=\begin{pmatrix}
C(z)+DS(z)&0&0&0\\
0&S(z)&1&0\\
0&1&S(z)&0\\
0&0&0&C(z)+DS(z)
\end{pmatrix},\qquad
\mathcal R(0)=P,\qquad h=-P\mathcal R'(0)-\tfrac u4I.
\end{equation}
The identities $C(x+y)=C(x)C(y)+gS(x)S(y)$, $S(x+y)=S(x)C(y)+C(x)S(y)$, and $C^2-gS^2=1$ establish the difference Yang--Baxter equation. They can be checked directly from the formal series or their differential equations. The retained exact $8\times8$ audit reduces every Yang--Baxter entry using these identities and checks the displayed Hamiltonian normalization. This audit supplements the standard transfer theorem; it does not formalize that theorem.

\paragraph{Imported transfer/boost input.}
The standard input used here has three parts: (i) regular difference Yang--Baxter transfer matrices commute at different spectral parameters; (ii) their logarithmic derivatives at the regular point give commuting charges whose local densities stabilize at each fixed order once the ring is sufficiently large; and (iii) differentiation and telescoping identify the formal bulk boost with the next logarithmic derivative, within that commuting family~\cite[Section 2, Eqs. (2.8)--(2.20)]{GM1995}. This is an imported all-order result, not an inference from finite fixtures.

For the specialization \eqref{eq:Rmatrix}, the displayed Hamiltonian identity fixes the spectral sign and its scalar shift changes no commutator. Repeated bulk boosts and linear combinations therefore keep \eqref{eq:recursion} in the conserved span. The free normalization, anchored coefficient map, and periodic CAR descent used in this paper are justified separately below; none is inferred merely from commutation of finitely many tested charges.

For clarity about the finite coefficient map, take a term $vM$ of $[h_b,q]$ with leftmost site $a$. Its contribution to a word anchored at $z$ in the formal position-weighted commutator has coefficient $(z+b-a)v$. Summing the $zv$ terms gives $z$ times the ordinary translation-class commutator, which vanishes for a conserved $q$. What remains is precisely $(b-a)v$, the definition of $\mathcal B$. This justifies the finite anchored algorithm within the transfer family. It does not assert that boosting an arbitrary conserved operator always preserves conservation.

To extract the bulk identity from the imported transfer result, fix an order and take a spin ring at least twice the largest commutator envelope. Distinct translation orbits of nonidentity finite Pauli words have disjoint supports in the Pauli-word basis of this matrix algebra. Hence a vanishing periodic commutator forces every orbit coefficient sum to vanish; its identity coefficient is zero by trace cyclicity. This is the vanishing translation-class identity, not a literal finite-ring boost formula.

Each constructed word is even and local. The local even Jordan--Wigner map preserves products on a common interval and is translation equivariant there. It therefore carries that bulk translation-class identity to the even CAR algebra. On a sufficiently large ring, all words embed without mode identification. The cyclic translation sum of every difference $\tau_aM-\tau_bM$ is zero, proving conservation in the full periodic CAR algebra. A conservative $N\ge4R+2$ is sufficient for the largest densities and their commutators used here. This descent does not equate periodic spin boundary conditions with a full-Fock periodic fermion ensemble.

Every operation in the recursion is finite at fixed $R$. Starting from $q_1=-h$, commutators preserve number conservation, and two boosts preserve Hermiticity. The support rises by at most two per recursion step. The free recurrence \eqref{eq:boostfree} removes the lower harmonics exactly; its leading coefficient $r(r+1)>0$ proves the triangular span at every required odd hopping distance. An explicit $q_9$ fixture, with ten-site support and polynomial degree eight, remains a finite check rather than the justification of this induction.

\section{Complete two-site charge certificate}\label{app:q3}
Define $\gamma_{2x}=c_x+c_x^\dagger$, $\gamma_{2x+1}=-i(c_x-c_x^\dagger)$, so that $\gamma_a\gamma_b+\gamma_b\gamma_a=2\delta_{ab}$. In the table, $J=(j_1,\ldots,j_k)$ denotes the ordered word $\gamma_{j_1}\cdots\gamma_{j_k}$, and each row contributes the stated coefficient times $u^p$. These are all nonzero terms of $q_0$ in \eqref{eq:q3}.
\begin{center}
\begin{tabular}{ccc@{\hspace{1cm}}ccc}
\toprule
$J$ & $p$ & Coefficient & $J$ & $p$ & Coefficient\\\midrule
$(0,1,2,3)$&1&$1/4$ &$(0,3)$&2&$i/8$\\
$(0,1,2,5,6,7)$&2&$-i/8$ &$(0,5,6,7)$&1&$1/4$\\
$(0,1,2,7)$&1&$1/4$ &$(0,7)$&0&$i/2$\\
$(0,1,3,4,6,7)$&2&$i/8$ &$(1,2)$&2&$-i/8$\\
$(0,1,3,6)$&1&$-1/4$ &$(1,2,3,4)$&1&$-1/4$\\
$(0,1,4,5)$&1&$-1/4$ &$(1,3,4,6)$&1&$-1/4$\\
$(0,2,3,5)$&1&$1/4$ &$(1,3,5,7)$&1&$-1/4$\\
$(0,2,4,6)$&1&$-1/4$ &$(1,4,6,7)$&1&$-1/4$\\
$(0,2,5,7)$&1&$-1/4$ &$(1,6)$&0&$-i/2$\\\bottomrule
\end{tabular}
\end{center}
Their coefficient absolute sums by degree are $1,3,1/2$. Each Majorana word is unitary, so the norm bound in \eqref{eq:q3bound} follows without numerical eigenvalues. Hermiticity, number conservation, and the free limit follow by direct multiplication using the CAR.

Here is a reproducible finite proof procedure for conservation. Multiply ordered words by counting all cross-inversions, cancel repeated indices, and multiply coefficients in $\mathbb Q+i\mathbb Q$ with a separate nonnegative power of $u$. Expand
\begin{equation}\label{eq:raw}
\mathfrak r=\sum_{j=-3}^{1}[h_0,\tau_jq_0].
\end{equation}
There are 120 nonzero word/power terms before translation grouping, each spanning at most five sites. Shift each word so that its leftmost site is zero and add equal word/power coefficients. Every coefficient is zero. The supplementary exact program and raw coefficient list supply the full finite certificate, rather than only a reported eigenvalue or a floating residual. The same calculation verifies $[h_0+h_1,C_0]=A_1-A_0$.

To see why this finite certificate proves every stated ring size, partition \eqref{eq:raw} into translation classes. A class whose coefficients sum to zero is a finite linear combination of differences $\tau_aM-\tau_bM$. Summing over periodic translates annihilates each difference. For $N\ge10$ all local words embed without mode identifications, and disjoint even densities commute. Thus $[\sum h_x,\sum q_x]=0$ identically for every real $u$, and number conservation adds every real $\mu$. Direct modulo-CAR checks at $N=10,11,24,25$ separately test wrapping signs in both parities. The perturbation $q_x+(u/7)z_xz_{x+1}$ produces nonzero commutator remainders and is retained as a negative control.

\section{Arithmetic and formal interfaces}\label{app:formal}
The exact exponential estimate used in Section~\ref{sec:quant} follows from a finite Taylor sum with a geometric remainder. For $x>0$ and $x<n+2$,
\begin{equation}
e^x\le\sum_{k=0}^{n}\frac{x^k}{k!}
 +\frac{x^{n+1}}{(n+1)!}\frac1{1-x/(n+2)}.
\end{equation}
Indeed, after the first omitted term, successive term ratios are at most $x/(n+2)$. Taking $x=1001/3000$ and $n=16$ gives a rational number strictly below $1397/1000$. The saved script proves this rational inequality and the shell/cutoff inequalities with exact fractions. The real-exponential consequence in Lean assumes this analytic Taylor premise explicitly.

The arithmetic certificate is monotone in the required directions: increasing a nonnegative $\varepsilon$ increases every subtracted coupling term, while increasing integer $N\ge m$ decreases $4^{-(N-m+1)}/(1-4^{-N})$. The formal arithmetic conclusion therefore covers every real $0\le\varepsilon\le10^{-7}$ and every integer $N\ge24$, not a sampled grid. The analytic alias theorem has the stronger condition $N\ge m+2$; it is satisfied at $m=8$, $N\ge24$.

The exact local-versus-global normalization is also worth recording. If $A$ is a local $r$-site matrix and $\iota_N(A)$ its CAR representation on the full ring, an appropriate tensor ordering gives a unitarily equivalent matrix representation with
\[
\norm{\iota_N(A)}_{\op}=\norm A_{\op},\qquad
\Tr_N(\iota_N(A)^\dagger\iota_N(A))=2^{N-r}\Tr_X(A^\dagger A).
\]
The normalized trace agrees on the local subalgebra, hence scalar centering agrees too. For odd generators a tensor-order choice must preserve the CAR representation; this statement is about a finite algebra embedding and its trace, not an assertion of spin locality at a fixed ordering. These equalities explain why a local Hilbert--Schmidt coefficient cannot be reused unchanged on full-ring matrices.

The stationary-reduction module uses squared \emph{Hilbert--Schmidt} activity of an actual finite matrix. Its physical positive-drift bound is a premise. The source coefficient in \eqref{eq:R2gap} uses operator norm and cannot be inserted unchanged. For a $d\times d$ matrix,
\begin{equation}\label{eq:normbridge}
\norm A_{\HS}^2=\sum_{j=1}^d\norm{Ae_j}_2^2
 \le d\norm A_{\op}^2.
\end{equation}
Thus an operator-norm drift $\kappa_{\op}\norm A_{\op}^2$ supplies the Hilbert--Schmidt coefficient $\kappa_{\op}/d$. For full-ring matrices $d=2^N$; $d=4$ is appropriate only for a separately justified two-site local formulation. Positivity suffices for the finite-sum conclusion, but the constants are not equal.

For $R=2$, the safe direct implication from \eqref{eq:R2gap} and \eqref{eq:normbridge} is a full-ring coefficient $10^{-5}/2^N$. If one retains the stronger local Hilbert--Schmidt free bound in \eqref{eq:freegap} and redoes the perturbation comparison in that norm, a stronger local coefficient can be obtained; that alternative is not needed for the theorem or claimed as the present formal interface. The formal reduction remains conditional on a physical lower bound and commutation premise. Neither the number of declarations nor the exact rational subtraction discharges them.

\section{Exact low temperature reference certificate}\label{app:lowT}
Reordering the even and odd sites of the eight-site reference covariance gives
\[
P_\infty=\begin{pmatrix}I_4/2&B/\pi\\B^{\top}/\pi&I_4/2\end{pmatrix},\qquad
B=\begin{pmatrix}
1&-1/3&1/5&-1/7\\
1&1&-1/3&1/5\\
-1/3&1&1&-1/3\\
1/5&-1/3&1&1
\end{pmatrix}.
\]
Set $p_0=3.141592<\pi$, $a=10^{-5}$ and $s=p_0(1/2-a)$. The matrix $s^2I_4-BB^{\top}$ has strictly positive exact rational Sylvester minors. The saved certificate contains all four fractions and an independent exact $LDL^{\top}$ factorization. Positivity gives $\norm B<s<\pi(1/2-a)$, establishing $a_{8,\infty}>a$. The known analytic bound $p_0<\pi$ is also checked against the pinned mathlib theorem. The rational matrix calculation does not itself establish that analytic fact.

For $N\ge10^{17}$, the quadrature correction is at most $192/N$. At the claimed parameter endpoint,
\[
\delta\le21\cdot10^{-33},\qquad e\le9/(4\cdot10^{16}),\qquad
4(8)(200000)e<(38\cdot10^{-6})^2.
\]
The free-state alias numerator is $2^8(8)(15!!)(48)=199264665600$. These rational checks and the final positive drift subtraction are reproducible from the supplied exact script. The physical particle--hole, frame, entropy, trace-distance and quadrature arguments remain analytical unless explicitly listed in the formal coverage map.

\section{Claim and evidence guide}\label{app:claims}
The main results can be audited independently of the research-stage chronology. The supplementary machine-readable map identifies the exact files and primary-source versions behind each row.
\begin{center}\small
\begin{tabularx}{\textwidth}{@{}p{0.18\textwidth}p{0.36\textwidth}X@{}}
\toprule
Claim & Mathematical support & Verification boundary\\\midrule
Theorem~\ref{thm:free} & Block identity, Gram positivity, degree bound, Rolle zero count & The free obstruction now has a local Lean verification. The occupation and linear replacement statements are covered separately below.\\
Theorem~\ref{thm:main} & Positive moment determinant, normalized conserved span, scalar kernel, joint local limit & Uses standard transfer/boost and fermionic locality/KMS results; fixed $R$; the new low-temperature modulus is separate.\\
Theorem~\ref{thm:R2} & Explicit $q_3$, full-state response, free aliasing, rational subtraction & Universal local CAR certificate and exact arithmetic; no covariance-only interacting shortcut.\\
\shortstack[l]{Proposition~\ref{prop:lowstate}\\Corollary~\ref{cor:lowT}} & Auxiliary CAR vacuum, energy counting, entropy duality, exact eight-site floor & Full interacting state estimate; only the scalar composition and rational floor are formalized.\\
Matrix gauge and traces & Direct finite complex-matrix expansions and trace cyclicity & Proved in scoped Lean; hypotheses are explicit.\\
Stationary reduction & Nonnegative finite sum with a strict activity bound & Lean premise is Hilbert--Schmidt drift; physical bridge and dimension factor remain analytic.\\
Formal coverage & Fourteen rebuilt inherited modules, plus four physical and low-temperature modules & Actual block-CAR and two-mode kernel; the full physical drift bridge remains analytic.\\\bottomrule
\end{tabularx}
\end{center}

\paragraph{Lean coverage update.} Six subsequent local Lean checks cover the free-ring obstruction in Theorem~\ref{thm:free}, the occupation and mixed-drift identities in Eq.~(7), and same-range linear replacement in Appendix~\ref{app:replacement}. The finite replacement retains the aggregate symbols. The convergent-input result uses positive finite reweighting. The interacting results remain outside this selection. These checks were performed locally. No hosted verification is claimed for this coverage update.

The inherited research also contains multiband flat-sector confinement, a six-site minimax residual, conditional stationary-distance bounds, and individually compact Kraus-channel consequences. They are preserved in the supplementary deferred-findings note. They are not needed for the present main theorem and are not promoted here to unrestricted coherent-control primitivity, growing-range uniformity, or arbitrary interacting ensembles.

\subsection*{Computational evidence and source access}\label{app:access}
Two copied exact programs, the rational modulus certificate and a Clifford/CAR audit, reproduced their retained outputs byte for byte. A later independently authored audit checked the displayed formulas, low-order charges, Yang--Baxter specialization, occupation identity, and small-ring full local states. Appendix~\ref{app:checks} records its finite scope and negative controls. These checks support the analytic arguments; they do not prove all charge orders, the joint local limit, or the complete physical theorem. Thirty-six new dense full-Fock tests additionally check the auxiliary vacuum construction, wrapping windows, zero modes and interacting non-Gaussian marginals, including a nonintegrable perturbation. These finite tests do not replace Proposition~\ref{prop:lowstate}.

The supplement identifies the canonical archive, source hashes, versioned primary papers, and exact claim dependencies. Bahn--Ko--Park's author manuscript has the title \emph{Dirichlet forms and symmetric Markovian semigroups on Z2-graded von Neumann algebras}; its final journal text was not obtained. Davies~\cite{DAV1977} and Evans~\cite{EVA1980} remain abstract/record-only comparisons. The published Stragier--Quaegebeur--Verbeure scan was inspected directly. The access ledger distinguishes inspected full texts from records and previews; the historical full-text gaps remain open. The comparisons made here do not establish universal priority.

\subsection*{Independent checks and their limits}\label{app:checks}
A separately authored AI audit inspected the manuscript and primary passages and computed the following checks. It had access to the retained derivations, so it was not a blind review. Exact arithmetic and floating diagnostics are distinguished here; the accompanying programs and receipts retain the full details.
\begin{itemize}\setlength{\itemsep}{1pt}
\item A five-atom rational measure satisfies the determinant/integral and cofactor identities for $R=1,\ldots,9$; exact endpoint determinants are positive for $R=1,\ldots,10$. Forty 60-digit Fourier cases at $R\le8$ test the cancellations. These finite ranges do not establish the general moment theorem.
\item Independent Clifford multiplication reproduces all 18 terms of $q_3$ and the 120-term raw commutator. The charges $q_1,q_3,q_5,q_7$ pass conservation, Hermiticity, number, and free-normalization checks. Five rings $N=10,11,24,25,26$ test wrapping signs; a wrong density leaves four nonzero translation-class terms. An independent $8\times8$ polynomial reduction checks Yang--Baxter and the Hamiltonian normalization, not the all-order transfer theorem.
\item Twenty random complex $8\times8$ matrices test the occupation and scalar-gauge identities, with maximum errors below $4.1\times10^{-15}$. Forty-eight full-marginal cases on $N=5,\ldots,8$, including wrapping intervals and couplings up to $|u|+|\mu|=0.002$, satisfy the local-state modulus. Negative controls reject unsigned permutations and a Gaussian reduction of the interacting state. These floating checks do not certify the $N\ge24$ theorem or any thermodynamic limit.
\item A separate low-temperature science audit reconstructs the full complex two-site free-drift form in all 256 entries and the conserved charge. Thirty-six additional full-Fock tests include odd coherences and Fermi zero-mode pair coherences. Exact counterexamples show why translation invariance and the $2/N$ zero-mode allowance cannot be dropped. This audit also supplies the entropy refinement used in Section~\ref{sec:lowT}; finite diagnostics do not replace its analytical proof.
\item Exact fractions independently reproduce \eqref{eq:arithmetic} and its failed sufficient-bound controls. The historical audit checked 104 signatures against pinned objects. The accepted extension checkpoint rebuilt all fourteen inherited scientific modules and the audit from source, then added the physical and low-temperature modules described in Section~\ref{sec:verification}. Physical hypotheses not listed there remain analytic.
\end{itemize}

The second whole-manuscript review separately checked the exact backed-up first-review output. Its new finite diagnostics included complex-covariance states with odd and anomalous coherences, full-density linear replacement and Fourier normalization, and Gibbs energy bounds. An independent exact Clifford reconstruction reproduced the local conservation certificate. The supplementary report distinguishes these checks from the analytical all-order and thermodynamic arguments; unchanged Lean sources were pin-verified, not redundantly recompiled.

\section{Research method and contributions}
Mark Gladden conceived and directed the AbPh research program at EQP AI and specified its research and publication workflow. The retained candidate record documents substantive OpenAI-model contributions to hypothesis generation, derivations, symbolic and numerical code, literature comparison, criticism, scoped formalization, and manuscript writing. Narrative catalysts motivated hypothesis generation; they are not mathematical evidence.

The criticisms and audits in this lineage are internal AI research controls, not external human peer review. This account does not assert that the author independently checked every proof or that a human referee has validated the analytic theorem. Historical critic scores are not publication evidence and are not used here. The earlier manuscript received a source-grounded editorial review followed by a distinct internal post-critic evaluation. The subsequent low-temperature extension received a separate science audit, then two distinct whole-manuscript critic/refine reviews; the second reviewed the exact backed-up output of the first. These are different stages: the science audit's approval does not stand in for a whole-manuscript evaluation, and the earlier post-critic evaluation did not cover the later extension. None constitutes external human peer review, an exhaustive priority search, or a formal verification of the full physical theorem.

\section*{Acknowledgments and availability}
The author acknowledges the mathematical and physical ingredients cited at their points of use, and the contributors to Lean and mathlib. Citation implies neither participation nor endorsement. The accompanying editable review package contains the manuscript, figure source, claim/source map, precise verification boundaries, and reproduction receipts. The preserved canonical research archive and primary-source index supply the underlying analytic derivations. A public archival release and independent human specialist review of the manuscript remain publication gates; no public DOI is claimed. Any public evidence deposit must also clear redistribution rights for third-party full texts; source links alone do not grant those rights.

\bibliographystyle{unsrtnat}
\bibliography{references}

\par\smallskip\noindent\textit{Manuscript license.} \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}. Copyright \textcopyright\ 2026 Mark Gladden.
\end{document}